\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Forcing finite graphs from star forests in London's degree-preserving game},pdfauthor={Hugo}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\B}[2]{B_{#1}(#2)}
\newcommand{\F}[2]{F(#1,#2)}
\title{Forcing finite graphs from star forests\\in London's degree-preserving game}
\author{Hugo Penna de Bediaga Hickman}
\date{28 December 2026}
\begin{document}
\maketitle
\begin{abstract}
In London's degree-preserving Builder--Chooser game, every finite simple graph can be forced as a subgraph of a board that starts as a disjoint union of stars. The key is that the two possible outcomes of a round can share vertices. If those vertices belong to one part of a complete multipartite target, the outcomes need no common edge. We use this observation first to build a complete bipartite graph and then to add one part at a time. The construction answers London's Conjectures 7.2 and 7.5 and his question on seeds of arbitrarily large girth. We give explicit bounds and a Lean~4 formalization.
\end{abstract}

\section{How can both choices keep the same vertex?}
Suppose Builder has just added the vertex needed to finish a construction. Chooser can throw away either half of the edge set. How can Builder make sure that this last vertex is useful in both halves?

The answer is to give it two disjoint sets of neighbours. More importantly, the same trick works for several new vertices at once, provided that no edge between them is needed. This is why the proof builds an entire part of a multipartite graph before trying to grow a clique.

\paragraph{Rules.}
We follow London \cite[Definitions 2.1 and 2.2]{London}, who introduced a degree-preserving variant of the game of Pettie, Tardos and Walczak \cite{PTW}. The initial board, or \emph{seed}, is a finite simple graph. In each round Builder chooses a matching, deletes its edges, adds one vertex and joins it to precisely the endpoints of the matching. Builder partitions all edges of this intermediate graph into two classes. Chooser keeps either class. All vertices remain. A strategy must work for every sequence of choices. A copy need only preserve edges, so extra edges are harmless.

Write $\B r m$ for the complete $r$-partite graph with $m$ vertices per part and $\F w n$ for the disjoint union of $w$ copies of $K_{1,n}$. Put
\[
 N_0(m)=m,\qquad T_0(m)=0,\qquad D(m)=m2^m,
\]
\[
 N_{s+1}(m)=N_s(D(m)),\qquad T_{s+1}(m)=T_s(D(m))+m.
\]
\begin{theorem}\label{main}
Let $s\ge0$, $m\ge1$, $N=N_s(m)$ and $T=T_s(m)$. Builder can force $\B{s+2}m$ from $K_{N,N}$ in $T$ rounds and from $\F{D(N)}N$ in $N+T$ rounds.
\end{theorem}
The starting forest has $(N+1)N2^N$ vertices. Its size is the price paid here for removing every cycle from the seed.

\newpage
\section{From stars to a complete bipartite graph}
\begin{lemma}\label{stars}
For $m\ge1$, Builder can force $K_{m,m}$ from $\F{D(m)}m$ in $m$ rounds.
\end{lemma}
\begin{proof}
After $t$ rounds, keep track of $m2^{m-t}$ centres and $t$ shared vertices. Each centre is adjacent to every shared vertex and still has $m-t$ private leaves. All these roles are disjoint. Initially the centres and leaves are those of the stars.

For $t<m$, match each centre to one of its unused leaves. The leaves are private, so the edges form a matching. The new vertex is adjacent to all the centres. Each centre has spent one leaf and kept all its edges to the previous shared vertices.

Split the centres into two equal sets, left and right. Give the first class every intermediate edge incident to a right centre and give the second class all remaining edges. If Chooser keeps the first class, retain the right centres. Otherwise retain the left centres. Every required edge at a left centre goes to a leaf or a shared vertex, neither of which is a right centre. Thus both choices preserve the claimed configuration with $t+1$ in place of $t$.

At $t=m$ the $m$ surviving centres and the $m$ shared vertices give $K_{m,m}$.
\end{proof}

For example, eight two-leaf stars suffice to force a square. Four centres survive the first round and two survive the second. Both are adjacent to both new vertices. The edges from the new vertices to the spent leaves have no further role.

\section{Adding a part without losing the previous ones}
\begin{lemma}\label{rotate}
If a board contains $\B r{D(m)}$ with $r\ge2$ and $m\ge1$, Builder can force $\B{r+1}m$ in $m$ further rounds.
\end{lemma}
\begin{proof}
After $t$ rounds we want $r$ old parts of size $m2^{m-t}$ and a new part of size $t$, with every edge between distinct parts present. Initially the new part is empty.

Suppose $t<m$. Write $2q=m2^{m-t}$. Split each old part $p\in\mathbb Z/r\mathbb Z$ into left and right halves, labelled $L_{p,i}$ and $R_{p,i}$ for $1\le i\le q$. Choose the matching
\[
 M=\{L_{p,i}R_{p+1,i}:p\in\mathbb Z/r\mathbb Z,\ 1\le i\le q\}.
\]
Every edge exists since $p+1\ne p$. The cyclic shift is a permutation, so each old vertex is matched exactly once. Every deleted edge crosses from left to right. All edges required within either half survive, as do all edges from old parts to the new part.

The fresh vertex now sees every old vertex. Add it to the new part. Put every intermediate edge incident to any right vertex into one class and all other edges into the other class. Whichever half survives, it keeps all $t+1$ vertices of the new part as common neighbours. No edge inside that part is needed. This proves the invariant, and at $t=m$ all $r+1$ parts have size $m$.
\end{proof}
\newpage
\section{Iteration and consequences}
\begin{proof}[Proof of Theorem~\ref{main}]
For $s=0$ the bipartite seed is already the target. Suppose the bipartite assertion holds for $s$ and every part size. Apply it with part size $D(m)$ to obtain $\B{s+2}{D(m)}$ in $T_s(D(m))$ rounds. Lemma~\ref{rotate} adds one part in $m$ rounds. These are exactly the recurrences for $N_{s+1}$ and $T_{s+1}$. For the forest assertion, first apply Lemma~\ref{stars} with $m$ replaced by $N$. The bipartite strategy works on the resulting copy since each partition rule assigns even the surplus edges.
\end{proof}

\begin{corollary}\label{cliques}
For $k,g\ge3$, take $N=N_{k-2}(1)$ and $T=T_{k-2}(1)$. In London's notation,
\[
 \rho(k)\le T,\qquad s(k)\le 2N,\qquad \rho(k,g)\le N+T .
\]
\end{corollary}
\begin{proof}
The target $\B k1$ is $K_k$. The bipartite seed is triangle-free, which gives the time and vertex bounds. The forest contains no cycle of length less than $g$, for every $g$. Thus the same forest works for all girth requirements \cite[Sections 7.1 and 8.2]{London}.
\end{proof}

This proves Conjecture~7.2 of \cite{London}. For $K_5$ the bipartite strategy reads
\[
 K_{2048,2048}\ \xrightarrow{8}\ \B 38\ \xrightarrow{2}\ \B 42\
 \xrightarrow{1}\ K_5 .
\]
The labels count rounds. In particular $\rho(5)\le11$. No optimality is claimed. Every finite simple graph embeds in a sufficiently large clique, so every such graph is forceable from a star forest, including targets with isolated vertices.

\paragraph{Compatible support.}
For $k\ge3$, apply Theorem~\ref{main} with $s=k-2$ and $m=4$. Label the vertices of part $p$ by $(p,0),\ldots,(p,3)$. Columns 0 and 1 form two disjoint cliques. For $j=0,1$, match $(p,j)$ to $(p+1,j+2)$, taking part indices modulo $k$. The partners are distinct and outside both cliques. The two support matchings therefore have a matching as their union. This gives the conclusion of \cite[Definition 7.3 and Conjecture 7.5]{London} without assuming that one clique can already be forced.

\paragraph{Formal verification and disclosure.}
The accompanying \texttt{London.lean} uses Lean 4.12.0 and its standard library. In namespace \texttt{London}, \texttt{Can} places the matching and partition before the universal choice of side. Theorem~\ref{main} corresponds to \texttt{multipart\_forcing} and \texttt{forest\_multipart}. The declaration \texttt{forest\_universal} covers arbitrary targets on $\mathrm{Fin}(k)$. The predicate \texttt{Forest} requires every nonempty subgraph to have a vertex of degree at most one, excluding cycles. The numerical minima above are interpreted in the text. AI tools assisted with the construction, formal proofs and writing.

\end{document}